\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Minimum genus through very general points}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Minimum Geometric Genus Through Very General Points on a Surface},
  pdfkeywords={curve interpolation, geometric genus, Kodaira dimension, canonical volume}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}

\newcommand{\ZZ}{\mathbb Z}

\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Minimum Geometric Genus Through Very General Points on a Surface}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let $G_S(N)$ be the least geometric genus of an integral curve
through $N$ very general points of a fixed smooth complex projective
surface $S$. For $S$ of general type we determine $G_S(N)$ for
every sufficiently large integer $N$. If $V$ is the canonical volume,
then $G_S(N)=N+\sqrt{2VN}+O_S(1)$. We compute the bounded term
from the numerical divisor lattice of the minimal model and show
how to recover the lattice minima from the sequence of genera.
We characterize the classes attaining the minimum and prove that
every minimizing curve on the minimal model is smooth or has only
ordinary nodes. The key step is a restriction theorem for
pluricanonical sections on the normalization, uniform in an
additional divisor of bounded degree. We also determine the growth
in the other Kodaira dimensions and give a sharp genus threshold
for lifting rational functions with controlled polar degree.
\end{abstract}


\section{Introduction and main results}
\label{sec:genus}

Let $S$ be a smooth integral projective surface over $\mathbb C$.
Among the integral curves through $N$ very general points of $S$,
what is the smallest genus of the normalization? We denote this
minimum by $G_S(N)$. We keep the surface fixed as $N$ grows and
allow both the numerical class and the line bundle to vary.

For a surface of general type the first two terms of the answer
are $N$ and $\sqrt{2VN}$, where $V$ is the self-intersection
of the canonical class on a minimal model. The remaining bounded
term records which integral divisor classes can interpolate the
points. We compute it for every sufficiently large $N$ and
determine all classes attaining the minimum. In particular, two
curves of least genus through the same points can have different
numbers of nodes, even when one of them is smooth
(Examples~\ref{ex:A2} and~\ref{ex:other}).

\paragraph{Relation to connecting genus.}
For $N\ge2$ this is the surface case of the $N$-connecting genus
of Chen, Lazarsfeld and Moretti \cite{CLM}. We explain the
equivalence with their formulation in terms of dominant evaluation
maps in Section~\ref{sec:families}. Arapura and Archava
\cite[Corollaries~3 and~4]{AA} proved that $G_S(N)\ge N$ for
$\kappa(S)\ge0$, with strict inequality in general type.
For a general member $C$ of an $N$-connecting family on such
a surface, \cite[Theorem~1.2]{CLM} gives the stronger estimate
$g(C')\ge N+K_S\cdot C/2$, where $C'$ is the normalization.
On a minimal surface of general type their Remark~1.4 gives
$K_S\cdot C\ge(1-o(1))\sqrt{VN/2}$.

The construction in \cite[Example~1.5]{CLM} also yields the
upper bound $N+O_S(\sqrt N)$ on surfaces of nonnegative Kodaira
dimension. Indeed, take the first multiple of a fixed very ample
class whose complete linear system has dimension at least $N$.
Consecutive dimensions differ by $O_S(\sqrt N)$ in this range,
as do the genus of a smooth member and the dimension of its system.
This already gives the limiting ratio one in the surface case of
\cite[Problem~1.8]{CLM}. The joint asymptotic in their Theorem~E(ii)
requires the hypersurface degree to exceed $r_n(N)\to\infty$.
Our question is to determine the correction to $N$ on a fixed
surface, down to the integer at which each change of canonical
degree occurs.

\begin{theorem}[Genus and Kodaira dimension]\label{thm:kod}
The function $G_S$ is birationally invariant. For all sufficiently
large $N$ its behaviour is as follows.
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule
$\kappa(S)$ & $G_S(N)$\\
\midrule
$-\infty$ & $q(S)$\\
$0$ & $N$\\
$1$ & between $N+1$ and $N+C_S$\\
$2$ & $N+\sqrt{2V N}+O_S(1)$, where $V=K_{S_{\min}}^2$\\
\bottomrule
\end{tabular}
\end{center}
Here $q(S)=h^1(S,\mathcal O_S)$ and $S_{\min}$ is a smooth
minimal model. In particular the eventual values determine
$\kappa(S)$, and in general type they give
\begin{equation}\label{eq:volume}
                    V=\lim_{N\to\infty}
                         \frac{(G_S(N)-N)^2}{2N}.
\end{equation}
\end{theorem}

We give the more precise formula in the last row. Replace $S$
by its minimal model, write $K=K_S$, $p_g=h^0(S,K)$,
$q=q(S)$, and let $\Lambda$ be the lattice of divisors modulo
numerical equivalence. Put
\[
 V=K^2,\qquad d=\gcd\{K\cdot L:L\in\Lambda\}>0.
\]
Thus $d\mid V$. For $t\in d\ZZ$ set
\begin{align}
 \mu(t)&=\min_{K\cdot L=t,\ L\in\Lambda}
                        (t^2/V-L^2),\label{eq:mu}\\
 B(t)&=p_g+\tfrac12\bigl(t^2/V-t-\mu(t)\bigr),\qquad
 t_N=\min\{t\in d\ZZ_{>0}:B(t)\ge N\}.
 \label{eq:steps}
\end{align}
The minimum in \eqref{eq:mu} is attained by the Hodge index
theorem. It is the minimum squared norm of $L-(t/V)K$ for the
positive definite form given by minus intersection on $K^\perp$.
Translation by $K$ gives $\mu(t+V)=\mu(t)$ and $B(t+V)=B(t)+t$. The values of $B$
are integers by Riemann--Roch. Thus the data in the formula consist
of the two surface invariants $V,p_g$, the divisibility $d$ and
a finite list of minima in a negative definite lattice.

\begin{theorem}[Exact eventual genus in general type]\label{thm:steps}
For every smooth projective complex surface of general type
and all sufficiently large $N$,
\begin{equation}\label{eq:exact}
              \boxed{\quad G_S(N)=N+t_N+1-p_g .\quad}
\end{equation}
On the minimal model all minimizing curves are smooth or have
only ordinary nodes. There is a minimizer
of canonical degree $t_N$ with exactly
$B(t_N)-N$ nodes. In particular a smooth interpolating curve is
optimal at the ends $N=B(t)$ of the steps. The full list of
minimizing classes is given in Theorem~\ref{thm:classes}.
\end{theorem}
\paragraph{How the exact formula arises.}
At a fixed large canonical degree $t$, the Hodge index theorem
reduces the maximization of self-intersection to the finite
calculation in \eqref{eq:mu}. We choose a maximizing class that
intersects each contracted curve nonnegatively. Its linear systems,
as the line bundle varies in a Picard component, have total
dimension $B(t)$. At $t=t_N$ we use precisely $B(t_N)-N$
moving nodes to reduce the genus while retaining $N$ parameters.
Compare \cite[Proposition~2.3]{CFZ} for prescribed nodes in
multiples of a very ample class. Our systems may contract curves.

For the reverse inequality, the difficulty is to control an
arbitrary singular curve. The deformation bound involves
$h^0(C',\nu^*K)$, which can in principle exceed $p_g$.
A preliminary estimate places every potential minimizer in
the range of Proposition~\ref{lem:extend}. There the two spaces
of sections agree, and the dimension bound becomes
$N\le g(C')-1-t+p_g\le B(t)$. This forces $t\ge t_N$.
Allowing three extra poles in the restriction argument gives,
by duality, the separation needed for the nodality criterion
of \cite[Theorem~2.5]{DS}. Finally, Theorem~\ref{thm:inverse}
recovers the numerical data from the sequence itself.

\paragraph{A related lifting problem.}
Theorem~\ref{thm:lift} gives a sharp threshold for lifting a
rational function on $C'$ to the surface with controlled polar
degree. The proof of the genus formula uses only the restriction
result, which we prove separately. Appendices~\ref{sec:bundle}
and~\ref{sec:resolution} give alternative proofs of the lifting
and restriction results, respectively.

\section{Families of integral curves and normalization}
\label{sec:families}

In this section $S$ is arbitrary. Write $K=K_S$ and $q=q(S)$.
By a family we mean a reduced irreducible locally closed subset of
the Hilbert scheme parametrizing distinct integral curves, shrunk
to a smooth open of constant geometric genus. Countably many such
families suffice. Indeed one stratifies each Hilbert scheme by
Noetherian induction, spreading out the normalization of the
generic curve over a dense open. In characteristic zero this gives
a smooth proper family of normalizations there after shrinking,
with a finite birational map on each fibre. The genus is constant
on that open, as is the numerical class by flatness. Refine
the stratification so that each stratum consists either entirely
of curves with at most nodes or entirely of other curves.
This is possible since having at most nodes is open: the locus
of singular points with degenerate quadratic term is closed in
the relative singular locus and projects properly to the base.
For each stratum consider the incidence of $N$
ordered points on its curves. Remove from $S^N$ the diagonals,
the closures of all nondominant images, and the complements of
dense opens contained in the dominant images by constructibility.
The exceptional set is a countable union of proper closed subsets.
We may also require each point to lie in any fixed dense open
used below, including the isomorphism locus of a birational system.
The genera realized on the complement are precisely those of the
dominant strata. In particular, the exceptional set is chosen
simultaneously for all classes and all genera at a given $N$. This set of genera is nonempty by Bertini applied
to sufficiently ample systems and Lemma~\ref{lem:family} below.

Marking points on the normalizations has the same image fibrewise
by surjectivity. Conversely a dominant family of smooth curves
mapping birationally onto integral images gives such a stratum:
shrink the base so the images form a flat family, and take a
dense locally closed subset of its Hilbert image. Dominance is
unchanged on shrinking the irreducible parameter space.
For a birational map, choose the marked points in the common
open on which it is an isomorphism and take strict transforms.
The smooth projective normalizations are isomorphic. This proves
birational invariance. We use the classification of surfaces
and minimal models as in \cite{BeauvilleSurfaces}.

\begin{lemma}[Parameters and marked points]\label{lem:family}
Let a family as above have dimension $b$ and geometric genus $G$.
It interpolates $N$ very general points if and only if $b\ge N$.
For the normalization $\nu:C'\to C\subset S$ of a general member,
\begin{equation}\label{eq:dim}
 b\le h^0(C',\omega_{C'}\otimes\nu^*K^{-1})
     =G-1-K\cdot C+h^0(C',\nu^*K).
\end{equation}
\end{lemma}
\begin{proof}
The incidence variety of ordered $N$-tuples on members of
the family has dimension $b+N$. Dominance therefore requires
$b+N\ge 2N$. For sufficiency the tangent space of the smooth
stratum injects into the Hilbert tangent space
$H^0(C,\mathcal O_C(C))$ because $C$ is Cartier. A nonzero normal section remains nonzero on an open subset
of the smooth locus because $C$ is integral. Choose $N$
distinct smooth points successively so their normal evaluations
are independent. At the chosen points the incidence is smooth
over the base, since the universal curve is smooth there over
the base. The marked points supply all tangent directions along
$C$ and the family supplies all normal directions. The evaluation to $S^N$ is
therefore dominant by the differential criterion. This argument uses the dimension
of the Hilbert image, so redundant parameters cannot count
towards interpolation.

For the genus estimate, differentiate the family of normalizations
and their maps to $S$. A tangent vector to the base lifts locally
on the smooth source family. The differentials of these lifts
agree modulo the image of $T_{C'}$, giving a global section of the
normal sheaf of the map. Projection to its torsion-free quotient
still detects every tangent vector, since on the smooth locus of
$C$ we recover the embedded normal evaluation. The quotient is
$\omega_{C'}\otimes\nu^*K^{-1}(-R)$ with $R$ the effective divisor
of zeros of $d\nu$, by taking the determinant after saturating the
tangent line. This proves the inequality, and Riemann--Roch gives
the equality. Compare \cite[\S2]{DS} for the normal sheaf
argument for equigeneric families.
\end{proof}

On a minimal surface with nef $K$, set $t=K\cdot C\ge0$.
For $b\ge2$, Clifford's theorem applied on $C'$ to the line
bundle on the left of \eqref{eq:dim} gives
\begin{equation}\label{eq:cliff}
                             b\le G-t/2.
\end{equation}
Indeed if it is nonspecial, the first bound is $G-1-t$ instead.
The special case follows from its degree $2G-2-t$.

\section{Constructing families with a prescribed number of nodes}
\label{sec:nodes}

Imposing an ordinary node at a fixed smooth point of the surface
costs three linear conditions when first jets are independent.
Allowing the point to move restores two parameters. We verify
this count uniformly in a Picard component.

\begin{lemma}[Moving nodes]\label{lem:nodes}
On a smooth complex projective surface $S$ with $q=q(S)$,
let $H$ be a fixed globally generated divisor whose morphism
is birational onto its image. Consider components of the Picard scheme, indexed
by integers $k$ tending to infinity. Suppose the spaces of
sections form locally a vector bundle of rank $l=l(k)$ over
each component, and that
every corresponding line bundle $L$ is a sum
\[
                     L=kH+P,\qquad P\text{ globally generated},
                \qquad L^2\ge c k^2
\]
for a fixed $c>0$. For each fixed $M>0$, for all sufficiently large $k$ and every
integer $0\le\delta\le Mk$,
there is a family of integral curves of dimension
$l-1+q-\delta$ in these systems with exactly $\delta$ ordinary
nodes and no other singularities.
\end{lemma}
\begin{proof}
Work locally on the Picard component with a Poincar\'e bundle.
For $\delta>0$ choose $\delta$ general points where the morphism by $H$ is
an isomorphism onto an open of its image, with no other points
above their images. The Hilbert polynomial of the image has
degree two. Thus for some $a=O(\sqrt{\delta}+1)$ polynomials
of degree $a$ in the coordinates of $H$ interpolate arbitrary
values at these points. This follows by successive choice of
independent evaluations. For $\delta=0$ take $a=0$ and omit the marked-point
conditions throughout.

The polynomials of degree $a+1$ through the points have no other
base points as follows. For any other point choose a common affine chart
for its image and the marked images. If the degree-$a$ interpolants
$f_i$ with values $\delta_{ij}$ all vanish there, use $1-\sum f_i$.
Otherwise multiply a nonvanishing $f_i$ by a linear function vanishing
at the $i$th image and nonzero at the extra point. Homogenizing
gives the claimed separation. At the marked points, products
of the interpolants with linear forms vanishing at the respective
images span the cotangent spaces, since the morphism is locally
an isomorphism there. Nakayama gives generation of the ideal.
On blowing up the chosen points, with
exceptional curves $E_j$, the divisor
$(a+1)H-\sum E_j$ is therefore globally generated, suppressing
pullback notation. So is $L-2\sum E_j$, since $k\ge 2a+2$.
Its square is $L^2-4\delta>0$. The associated morphism has
two-dimensional image. Bertini's smoothness and irreducibility
theorems give a smooth integral general member. Its restriction
to each $E_j$ lies in a base point free series of degree two,
so it meets $E_j$ transversely in two distinct points. Blowing
down gives precisely the required ordinary nodes.

At the prescribed points the $3\delta$ conditions for vanishing
to order two are independent. To see this, square the interpolant
for one point and multiply it by sections of $H$ supplying all
first jets there, and by a section of the remaining globally
generated bundle nonzero there. All other first jets vanish.
Independence persists on an open in the product of the Picard
component and the configuration space. Over this open the projectivized kernel of the evaluation map
has dimension $q+2\delta+l-1-3\delta$.
Over the open of distinct centres, blow up the universal surface
at the marked sections. Smoothness and geometric integrality
of the strict transform and transversality along each exceptional
divisor are open conditions near the member just constructed
(use the relative divisor after subtracting twice the exceptional
divisors). Thus the desired nodal locus contains a nonempty open. Forgetting
the ordered nodes has finite fibres and the curve determines
its own line bundle. Passing to a locally closed family of
images gives the stated dimension.
\end{proof}

\section{The three smaller Kodaira dimensions}
\label{sec:small}

\begin{proof}[Proof of the first three rows of Theorem~\ref{thm:kod}]
For $\kappa=-\infty$ work on a product of a curve of genus $q$
with $\mathbb P^1$ by birational classification. Two general
points have distinct projections to the base. Any interpolating
integral curve therefore dominates the base and has genus at
least $q$. Graphs of rational functions on the base interpolate
any finite collection of general values by Riemann--Roch.

Suppose $\kappa=0$. The minimal surface has a finite \'etale
cover by a surface $T$ with trivial canonical bundle. On $T$ fix a very ample $H$. Take the least positive integer
$k$ for which the systems in the Picard component of $kH$ have
total dimension $b=h^0(kH)-1+q(T)\ge N$. The dimension is
given by Riemann--Roch and Kodaira vanishing, uniformly under
twists in $\operatorname{Pic}^0(T)$. Thus $\delta=b-N=O(k)$.
Lemma~\ref{lem:nodes} applies after reserving a fixed large
multiple $k_0H$ for the twist, by uniform Serre generation over
$\operatorname{Pic}^0(T)$ (use $k-k_0$ in the lemma).
Adjunction and $p_g(T)=1$ give geometric
genus $N$. Lemma~\ref{lem:family} gives interpolation on $T$.
The composed evaluation to $S^N$ remains dominant. The integral
images have geometric genus at most $N$ by Riemann--Hurwitz
applied to the induced finite map of normalizations.
Indeed, one may first shrink to a flat family of integral images.
The argument requires no birationality of the map onto the image.
The reverse bound is \eqref{eq:cliff}.

For $\kappa=1$ the minimal surface has an elliptic fibration and
$K$ is numerically a positive rational multiple of a fibre.
An interpolating curve through two general points is horizontal,
so that $t\ge1$. Inequality~\eqref{eq:cliff} gives $G\ge N+1$.
For the upper bound take a globally generated divisor $F$ pulled
back from a very ample divisor on the base and choose $A$ so
ample that both $A$ and $A-K$ are very ample. The systems
$|A+kF|$ are very ample, and by Kodaira vanishing their dimensions
increase by $A\cdot F$ at each step. Their sectional genera
increase by exactly the same integer since $F^2=K\cdot F=0$.
Choose the first system of dimension at least $N$ and apply
Lemma~\ref{lem:family} on its smooth locus.
\end{proof}

\section{The largest systems at fixed canonical degree}
\label{sec:construct}

From now on we compute the genus on a minimal surface $S$ of
general type. Thus $K$ is nef and big. For a divisor $D$ write
\[
 D=(K\cdot D/V)K+D^\perp,\qquad
 \|D^\perp\|^2=-(D^\perp)^2.
\]
If $T$ is an integral curve of canonical degree $a>0$,
adjunction gives $T^2\ge-2-a$, hence
\begin{equation}\label{eq:cone}
 \|T^\perp\|\le\sqrt{a^2/V+a+2}\le c_S a .
\end{equation}
Every integral curve of degree zero is a smooth rational
$(-2)$-curve by the Hodge index theorem and adjunction.

\begin{proposition}[Realization of the lattice minima]\label{prop:realize}
For every sufficiently large $t\in d\ZZ$ there exists a class $D$
attaining $\mu(t)$ with a Picard component of total system dimension
$B(t)$. In that component one can impose any $\delta=O(t)$
moving nodes as in Lemma~\ref{lem:nodes}.
\end{proposition}
\begin{proof}
Choose a minimizer with smallest intersection with a fixed
ample class among the finitely many minimizing numerical
classes. If $D\cdot E<0$ for some integral $E$ orthogonal to
$K$, then $D+(D\cdot E)E$ has the same square and canonical
degree and smaller ample degree. Thus $D\cdot E\ge0$ for all
such $E$. Here reflection is integral and preserves both invariants
since $E^2=-2$ and $K\cdot E=0$. No disjointness of the exceptional
curves is needed, and we do not claim nefness for every minimizer.
The norm $\|D^\perp\|$ is uniformly bounded by
periodicity.

Choose $m$ fixed and large so that $H=mK$ is globally generated
and gives a birational morphism. Indeed bigness gives
birationality for large divisible $m$. For generation we use
Reider's theorem \cite{Reider}. For a nef divisor $A$ with
$A^2\ge5$, a base point of $|K+A|$ requires a nonzero effective
divisor $T$ with
\[
              (A\cdot T,T^2)=(0,-1)\quad\text{or}\quad(1,0).
\]
For $A=(m-1)K$ with $m\ge3$, the value $A\cdot T=1$ is
impossible by divisibility. If $A\cdot T=0$, then $T^2$ is strictly
negative and even by the Hodge index theorem and adjunction parity.

Take $k=\lfloor t/(2mV)\rfloor$ and let $L$ be any line
bundle of class $D$. Both $L-K$ and $L-kH-K$ are nef and big
for large $t$. Indeed they are nonnegative on curves orthogonal
to $K$. On every other integral curve $T$ their intersections
are at least
\[
             \bigl(t/(2V)-1-c_S\|D^\perp\|\bigr)K\cdot T
\]
by \eqref{eq:cone}, and their squares tend to infinity.
For $A=L-kH-K$, the displayed coefficient exceeds one
eventually. Thus a nonzero effective $T$ with $A\cdot T\le1$
is supported on curves orthogonal to $K$. Then $T^2$ is negative
and even. Reider's theorem again gives global generation, now of
$P=L-kH$.

Kawamata--Viehweg vanishing \cite{LazPos} for $L=K+(L-K)$
and Riemann--Roch give
\[
        h^0(S,L)-1+q=p_g+(D^2-t)/2=B(t).
\]
This holds throughout a Picard component of $L$, so the cohomology
and base change theorem gives the vector bundle of sections. Since
$D^2=t^2/V-O(1)$ and $k$ grows linearly with $t$, the hypotheses
of Lemma~\ref{lem:nodes} hold.
\end{proof}

Periodicity gives, for large $t\in d\ZZ$,
\begin{equation}\label{eq:stepdiff}
  B(t)-B(t-d)=dt/V+O_S(1)>0,\qquad
  t_N=\sqrt{2VN}+O_S(1).
\end{equation}
Indeed $B(t)=t^2/(2V)-t/2+O_S(1)$ and
$B(t_N-d)<N\le B(t_N)$. Take $t=t_N$ and
$\delta=B(t)-N=O_S(t)$. Proposition~\ref{prop:realize}
gives a family of dimension $N$, interpolating by
Lemma~\ref{lem:family}. Adjunction gives the upper bound
\begin{equation}\label{eq:upper}
 G_S(N)\le 1+(D^2+t)/2-\delta=N+t_N+1-p_g .
\end{equation}

\section{Rational functions on the normalization}
\label{sec:extend}

For an integral curve $C$ put $\Delta(C)=p_a(C)-g(C')$,
the length of $\nu_*\mathcal O_{C'}/\mathcal O_C$.
The interpolation argument will use the following range:
\begin{equation}\label{eq:near}
 t=K\cdot C\longrightarrow\infty,\qquad
 \|C^\perp\|=o(t),\qquad \Delta(C)=o(t^2).
\end{equation}
By adjunction the last two conditions together are equivalent
to $2g(C')\sim t^2/V$ as $t\to\infty$. We first consider a wider
range for a big and nef divisor. Classical extension results,
such as \cite{Serrano} and \cite[Theorem~1.7]{Eno}, seek a
morphism on the surface extending one defined on the divisor.
Rational extensions also occur in
\cite[Theorem~6.11 and Proposition~7.2]{Eno} under additional
numerical or minimality assumptions. Here we start on the
normalization and allow a rational map
on the surface, controlling its polar degree. Appendix~\ref{sec:bundle} gives a
second proof by vector bundle instability.

Let $A$ be a big and nef integral divisor on a fixed smooth
projective complex surface. Within the next theorem use
$V=A^2$, $t=A\cdot C$ and perpendicular projection with
respect to $A$. For $u\in\mathbb C(S)^*$ put
$\beta_A(u)=A\cdot(u)_\infty$. The positive and negative parts
of the divisor of $u$ are linearly equivalent, with no common
components. Their common class $B$ satisfies $B^2\ge0$, so
$\|B^\perp\|\le\beta_A(u)/\sqrt V$. Their degrees against
any fixed very ample class $J$ are $O_{S,A,J}(\beta_A(u))$.

\begin{theorem}[Lifting functions of subquadratic degree]\label{thm:lift}
Consider a sequence of integral curves $C$ with $t\to\infty$ and
\begin{equation}\label{eq:half}
                \liminf \frac{2Vg(C')}{t^2}>\frac12 .
\end{equation}
Let $f\in\mathbb C(C')^*$ vary with pole degree $e=o(t^2)$.
For all sufficiently large $t$ it is the restriction of a
rational function $u$ on $S$ with $\beta_A(u)=O(e/t)$.
Any two sequences of lifts of the same functions with
$\beta_A=o(t)$ agree eventually. The implied constant in the
existence bound may depend on the gap in \eqref{eq:half}.
When $2Vg(C')/t^2\to1$ we have more precisely
\begin{equation}\label{eq:lift}
                 e=\bigl(t/V+o(t)\bigr)\beta_A(u).
\end{equation}
\end{theorem}
\begin{proof}
Constant functions lift as constants, so for existence we may
restrict to the nonconstant terms of the sequence. Write $G=g(C')$.
We have $K_S\cdot C=O(t)$, since
$C^2\ge-2-K_S\cdot C$ and
$|K_S\cdot C|\le O(t)+\|K_S^\perp\|\|C^\perp\|$ give
$\|C^\perp\|=O(t)$ on solving the resulting quadratic inequality.
Choose constants $1/2<c<\alpha<1$
such that $2VG/t^2\ge\alpha$ eventually. Adjunction gives
\begin{equation}\label{eq:defect}
      \|C^\perp\|^2+2\Delta(C)
        =t^2/V+K_S\cdot C+2-2G
        \le (1-\alpha)t^2/V+O(t).
\end{equation}
For $F=(f)_\infty$ and $k=\lfloor ct/V\rfloor$ consider
\[
 H^0(S,kA)^{\oplus2}\longrightarrow
      H^0(C',\nu^*(kA)(F)),\qquad
      (P,Q)\longmapsto \nu^*P-f\nu^*Q .
\]
The target line bundle has degree $kt+e<2G-2$ for large $t$.
By Clifford's theorem in the special case and Riemann--Roch
otherwise, the target dimension is at most
$1+(kt+e)/2=ct^2/(2V)+o(t^2)$. By Riemann--Roch the source
dimension is at least $c^2t^2/V-O(t)$, since
$A\cdot(K_S-kA)<0$ for large $k$. Thus there is a nonzero
kernel vector. Both entries are nonzero since $kV<t$ and
$f\ne0$. Indeed a nonzero section vanishing on $C$ would give
an effective divisor of negative $A$-degree $kV-t$.

Take $u=P/Q$. Remove the common divisorial part, leaving
effective divisors in a class $B$ with
$b=A\cdot B\le kV\le ct$. Neither divisor contains $C$. They have no common component,
so $B^2\ge0$. Since $u$ is nonconstant, the Hodge index theorem
gives $b>0$. Resolve the residual pencil by blowing up its
base points, including infinitely near points. At each step
subtract the common multiplicity $r_i\ge1$ of a general member
along the new exceptional curve. There is no fixed component
left after this subtraction and the square drops by $r_i^2$.
Nonnegativity of the square ensures termination. The final
pencil has square zero, so $\sum_i r_i^2=B^2$. If $v_i$ is
the multiplicity of the current strict transform of $C$ at
the centre, then
\[
     L:=C\cdot B-e=\sum_i v_i r_i,\qquad
     \sum_i v_i(v_i-1)\le 2\Delta(C).
\]
Here $v_i=0$ at centres off the strict transform. The first
identity is intersection with a fibre of the resolved
pencil on the strict transform of $C$. Its degree on the
normalization is $e$. The second follows
from the arithmetic genus drop at each blowup, since the final
strict transform still has arithmetic genus at least $G$. Since
$\sum_i v_i\le L$, Cauchy--Schwarz gives
\begin{equation}\label{eq:loss}
 L^2\le B^2(2\Delta(C)+L),\qquad
 0\le L\le B^2+\sqrt{2B^2\Delta(C)} .
\end{equation}

Put $U=tb/V$. We first claim $L<U$ for large $t$. Otherwise
$B^2\le b^2/V\le cU$ and
\[
    (1-c)U^2\le L(L-B^2)\le 2B^2\Delta(C)
                         \le (1-\alpha+O(1/t))U^2,
\]
contradicting $c<\alpha$. Now combine the two losses, from
the perpendicular directions and from the base points, by applying
Cauchy--Schwarz once more.
\begin{align*}
 U-e
 &\le \|C^\perp\|\|B^\perp\|+\sqrt{2\Delta(C)+L}\sqrt{B^2}\\
 &\le \sqrt{\|C^\perp\|^2+2\Delta(C)+L}\ b/\sqrt V\\
 &\le U\sqrt{1-\alpha+c+O(1/t)} .
\end{align*}
Since $c<\alpha$, the square root is at most $1-\varepsilon$
for some fixed $\varepsilon>0$ and all large $t$. This
proves $b=O(e/t)=o(t)$. If $2VG/t^2\to1$, the left side of
\eqref{eq:defect} is $o(t^2)$, so \eqref{eq:loss} and
$|C\cdot B-U|\le\|C^\perp\|b/\sqrt V$ give \eqref{eq:lift}.
If two lifts of polar degree $o(t)$ differ, their difference
has pole divisor of $A$-degree $o(t)$ by nefness. Its zero
divisor contains $C$ and has $A$-degree at least $t$, a
contradiction.
\end{proof}

\begin{example}[Sharpness from both sides]\label{ex:endpoint}
On $S=\mathbb P^2$ take $A$ to be a line. Let $P,Q$ be general
forms of degree $m\ge2$ meeting transversely in $m^2$ points.
Blow up these points and write $H$ for the pullback of a line and
$F=mH-\sum E_i$ for the fibre class of $[P:Q]$. Fix $s=1$ or $4$.
The system $|sH+2F|$ is base point free with square $s^2+4sm>0$.
By Bertini a general member is smooth and integral. It meets
each exceptional curve transversely in two distinct points:
the pencil has degree one there and its quadratic products
give the complete series of degree two. The plane image $C$
has degree $t=2m+s$ and precisely $m^2$ ordinary nodes. Thus
\[
 G=\frac{(t-1)(t-2)}2-m^2,\qquad
 e=(sH+2F)\cdot F=sm,\qquad
 \frac{2G}{t^2}-\frac12=
 \frac{(2s-6)m+s^2/2-3s+2}{t^2}.
\]
The last expression tends to zero from below for $s=1$ and
from above for $s=4$. The function $f=(P/Q)|_{C'}$ has degree
$e$. A lift of $f$ of polar degree $b<m$ would be represented
by coprime forms $U,W$ of degree $b$. Then $UQ-WP$ vanishes on
$C$ and has degree $b+m<t$, so it is identically zero. This forces
$P\mid U$, a contradiction. Thus the least polar degree is $m$,
whereas $e/t$ is bounded. Even strict pointwise inequality
$2G/t^2>1/2$ for every member does not suffice without a uniform gap.
\end{example}

We return to $A=K$ on a minimal surface of general type and put
$V=K^2$. For the related question of completeness of a
hypersurface series on the normalization, see Arsie and Galati
\cite[Theorem~2.1 and Corollary~2.6]{AG} on geometric
$k$-normality for curves with nodes and cusps. Here we restrict
sections from the surface itself, allow arbitrary singularities,
and need uniformity under additional poles on the normalization.

\begin{proposition}[Restriction to the normalization]\label{lem:extend}
Under \eqref{eq:near}, fix a positive integer $a$ and a bound
$h\ge0$. Uniformly for all effective divisors $W$ on $C'$ of
degree at most $h$, the restriction map followed by the inclusion allowing poles,
\begin{equation}\label{eq:restrict}
 H^0(S,aK)\longrightarrow H^0(C',\nu^*(aK)(W))
\end{equation}
is an isomorphism for all sufficiently large $t$ along the sequence.
The divisor $W$ may have multiplicities and may meet the preimages
of singular points. No generality assumption on $C$ is needed.
\end{proposition}
\begin{proof}
Injectivity follows from $K\cdot(aK-C)<0$. We give a direct
proof of surjectivity which does not use Theorem~\ref{thm:lift}.
Write $\Delta=\Delta(C)$ and fix $1/2<c<1$. Put
$k=\lfloor ct/V\rfloor$. Given a nonzero section $z$ on the
right, consider
\[
 H^0(S,kK)\oplus H^0(S,(k+a)K)\longrightarrow
 H^0(C',\nu^*((k+a)K)(W)),\qquad
 (P,Q)\longmapsto z\nu^*P-\nu^*Q .
\]
By Riemann--Roch the source has dimension at least
$c^2t^2/V-O(t)$. The target degree $(k+a)t+\deg W$ is below $2g(C')-2$
eventually. Clifford and Riemann--Roch bound its dimension by
$ct^2/(2V)+O(t)$. Thus a nonzero kernel vector exists. Both
entries are nonzero and neither vanishes identically on $C$
since $(k+a)V<t$.

Cancel common components of the zero divisors of $P,Q$ and
denote the residual divisors by $R,Z$, respectively. Then
$Z\sim R+aK$ and $\nu^*R\le\nu^*Z+W$ by the relation on $C'$. If $R=0$, the rational
section $Q/P$ is regular and we are done. Otherwise put
$b=K\cdot R\le ct$ and $D=R\cdot Z$. Since $D=R^2+ab\ge0$,
the Hodge index theorem rules out $b=0$ and gives
\[
 \|R^\perp\|^2\le b^2/V+ab,\qquad
 D\le b^2/V+ab,\qquad R\cdot C=(1/V+o(1))tb .
\]
Here $b\ge1$ makes the error uniform by \eqref{eq:near}.

Let $L$ be the degree of the common divisor of $\nu^*R,\nu^*Z$.
At each point of $C'$ the difference between the order of
$\nu^*R$ and the smaller of the two orders is precisely the pole
order of $z$. Hence $L=R\cdot C-\deg(z)_\infty$ and
$R\cdot C-h\le L\le R\cdot C$. In particular
$L=(1/V+o(1))tb$ uniformly in $W$. Let $\mathcal I$ be the ideal of the
scheme-theoretic intersection $R\cap Z$. For every integer $j\ge1$ we claim
\begin{equation}\label{eq:powerlength}
 jL\le\Delta+\binom{j+1}{2}D .
\end{equation}
In fact, for any two effective divisors without common components,
the same bound holds with $D$ their intersection number and $L$
the degree of the common zero divisor on $C'$ (neither divisor
may contain $C$). For $W=0$ this common divisor is $\nu^*R$.

To see this, set $M=\nu_*\mathcal O_{C'}$, viewed on $S$.
The ideal on each branch is generated by the element of smaller
order, so $M/\mathcal I^jM$ has length $jL$, summed over all
branches. The cokernel of $\mathcal O_C\to M/\mathcal I^jM$
is $M/(\mathcal O_C+\mathcal I^jM)$, a quotient of
$M/\mathcal O_C$ of length at most $\Delta$. The image is a
quotient of $\mathcal O_S/\mathcal I^j$. Locally the $i+1$
monomials of degree $i$ in the two equations generate
$\mathcal I^i/\mathcal I^{i+1}$ over $\mathcal O_S/\mathcal I$,
whose length is $D$ summed over the intersection.
Summing for $0\le i<j$ proves \eqref{eq:powerlength}, including
nonreduced and empty intersections. No equality between
$\mathcal I^j\mathcal O_C$ and $\mathcal O_C\cap\mathcal I^jM$
is required.

Take $j=\lfloor t/(b+aV)\rfloor$. Since $1\le b\le ct$,
eventually $j\ge1$ and $jb\ge t/(2(1+aV))$. By
\eqref{eq:powerlength} and $VD\le b(b+aV)$,
\[
 1+o(1)=\frac{VL}{tb}
 \le \frac{V\Delta}{jtb}+\frac{(j+1)(b+aV)}{2t}
 \le o(1)+\frac{1+c}{2}+\frac{aV}{2t}.
\]
This contradicts $c<1$ and proves surjectivity.
\end{proof}

Appendix~\ref{sec:resolution} gives a proof on a resolution that
does not use the length estimate.

\section{The lower bound for every singularity type}
\label{sec:lower}

We now show that the upper bound in \eqref{eq:upper} forces
every minimizer into the range \eqref{eq:near}. The first step
bounds the dimension of a pluricanonical series by Castelnuovo's
inequality. This step precedes the use of restriction.

\begin{proposition}[Curves close to the minimum]\label{prop:near}
Suppose $C$ contains $N$ very general points of $S$, $N\to\infty$,
and its geometric genus $G$ satisfies
\[
             G\le N+\sqrt{2VN}+o(\sqrt N).
\]
Then $t=K\cdot C=\sqrt{2VN}+o(\sqrt N)$ and
\eqref{eq:near} holds. If the error in the hypothesis is
$O(1)$, one has the sharper bounds
\[
 t=\sqrt{2VN}+O(1),\qquad
 \|C^\perp\|=O(\sqrt t),\qquad \Delta(C)=O(t).
\]
\end{proposition}
\begin{proof}
Use the countable stratification in Section~\ref{sec:families}.
The stratum containing $C$ has dimension $b\ge N$ and we can
work with its general member for the numerical assertions.
The class and geometric genus are constant on the stratum.
By \eqref{eq:cliff} we have $G\ge N$ and
$t\le 2(G-N)=O(\sqrt N)$.

Take $mK$ globally generated and birational as above. On the
normalization the complete series of its pullback gives a
birational map, since $C$ meets the open of isomorphism. Write
$r$ for the dimension of the series, necessarily at least two
since $G\ge N$. The Castelnuovo bound \cite{ACGH}, with
$mt-1=u(r-1)+v$ and $0\le v<r-1$, gives
\[
          G\le \binom{u}{2}(r-1)+uv
                       \le \frac{(mt)^2}{2(r-1)} .
\]
Hence $r=O(1)$. If $\nu^*K$ has a nonzero section, multiplication
by its $(m-1)$st power injects its space of sections into that
of $\nu^*(mK)$. Thus $h^0(C',\nu^*K)=O(1)$ and
\eqref{eq:dim} gives $t\le G-N+O(1)$.

In the other direction, adjunction and \eqref{eq:cliff} give
\[
 2N-2\le 2G-2-t\le 2G-2-t+2\Delta(C)=C^2\le t^2/V .
\]
Together with the upper bound on $t$ this gives the first
estimate. Substitution in
\[
 \|C^\perp\|^2=t^2/V-C^2,\qquad
 2\Delta(C)=C^2+t+2-2G
\]
gives the remaining claims, with the indicated improvements
when the error is bounded.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{thm:steps} and~\ref{thm:kod}]
By \eqref{eq:upper} a curve of least genus satisfies the
stronger estimates of Proposition~\ref{prop:near}. Work on the
general member of its stratum, keeping the same numerical class
and genus. By Proposition~\ref{lem:extend} with $a=1$,
$h^0(C',\nu^*K)=p_g$. Write $b$ for the dimension of this stratum.
Lemma~\ref{lem:family} and adjunction give the single chain
\begin{equation}\label{eq:budget}
 N\le b\le G-1-t+p_g
   =p_g+\frac{C^2-t}{2}-\Delta(C)
   \le B(t)-\Delta(C).
\end{equation}
Thus $B(t)\ge N$ and $t\ge t_N$. The first two inequalities
also give $G\ge N+t+1-p_g\ge N+t_N+1-p_g$.
This proves \eqref{eq:exact}, including the asserted
attainment by \eqref{eq:upper}. Equations
\eqref{eq:stepdiff} and \eqref{eq:exact} give the last
row of Theorem~\ref{thm:kod} and the limit
\eqref{eq:volume}.
\end{proof}

\begin{corollary}[Equality in the family bound]\label{cor:equal}
For large $N$ every minimizing curve through $N$ very general
points has canonical degree $t_N$ on the minimal model and
\[
            0\le\Delta(C)=p_g+(C^2-t_N)/2-N\le B(t_N)-N.
\]
Its stratum in Section~\ref{sec:families} has dimension $N$.
At $N=B(t)$ every minimizer is smooth on the minimal model and
its class attains $\mu(t)$.
\end{corollary}
\begin{proof}
Since $G=N+t_N+1-p_g$ and $t\ge t_N$, the first part of
\eqref{eq:budget} forces $t=t_N$ and $b=N$.
Substitute in the adjunction identity in \eqref{eq:budget}.
At a step endpoint $\Delta(C)=0$, which gives smoothness
and $C^2=t_N^2/V-\mu(t_N)$ by the displayed formula.
\end{proof}

\begin{theorem}[All minimizing classes and singularities]\label{thm:classes}
On the minimal model, for all sufficiently large $N$, put $t=t_N$.
A numerical class $D$ occurs among the minimizers through $N$ very
general points if and only if
\begin{equation}\label{eq:classes}
 K\cdot D=t,\qquad D\cdot E\ge0\ \text{for every $(-2)$-curve }E,
 \qquad \delta_D:=p_g+(D^2-t)/2-N\ge0 .
\end{equation}
Every such minimizer in class $D$ has exactly $\delta_D$ ordinary
nodes and no other singularities. In particular, smoothness means
$\delta_D=0$.
\end{theorem}
\begin{proof}
Necessity follows from Corollary~\ref{cor:equal}: an integral
curve of positive canonical degree is distinct from every
$(-2)$-curve. Conversely \eqref{eq:classes} gives
\[
 0\le\delta_D\le B(t)-N=O(t),\qquad
 \|D^\perp\|^2=\mu(t)+2(B(t)-N-\delta_D)=O(t).
\]
Repeat the proof of Proposition~\ref{prop:realize} after the
reflection step. The coefficient
$t/(2V)-1-c_S\|D^\perp\|$ still tends uniformly to infinity,
and $D^2=t^2/V-O(t)$. Thus generation and vanishing hold as
before and the total dimension is $N+\delta_D$. Applying
Lemma~\ref{lem:nodes} with $\delta_D$ nodes gives an interpolating
family of dimension $N$ and genus $N+t+1-p_g$. This proves
sufficiency. For fixed $N$ there are only finitely many such
classes by the norm bound. Intersecting the dense opens in the
marked evaluation images therefore realizes them all for the
same very general tuple. This asserts existence in each numerical
class, without prescribing the line bundle.

It remains to exclude worse singularities for \emph{every} minimizer.
Work on the stratum of a minimizing curve as in
Section~\ref{sec:families}. Its dimension is $N$, and we may
work with its general member since nodality is constant on the stratum
in the sense specified there. Write
$M=\omega_{C'}\otimes\nu^*K^{-1}$. Proposition~\ref{lem:extend}
with $a=1$ and $h=3$ gives, by Riemann--Roch,
\[
 h^0(M)=N,\qquad h^0(M(-W))=N-\deg W
 \quad(0\le\deg W\le3,\ W\text{ effective}).
\]
Indeed $h^1(M(-W))=h^0((\nu^*K)(W))=p_g$ by duality, even
for $W=3x$ or $2x+y$. Thus the evaluation on every subscheme
of length at most three is surjective. This is the separation
condition of \cite[Theorem~2.5]{DS}, see also \cite{BCD}.
We give the argument on our stratum to avoid any component
assumption. By Lemma~\ref{lem:family} its tangent space injects
into $H^0(M(-R))$, with $R$ the zero divisor of $d\nu$.
Global generation forces $R=0$, and hence the characteristic
map onto $H^0(M)$ is an isomorphism.

If a general member has a triple fibre of $\nu$ (or a larger
one), mark three distinct preimages of a common point. If two
branches are tangent, mark the corresponding pair. Either
configuration, if general, can be marked after a generically
finite separable base change: the incidence of such tuples in
the family of normalizations has finite fibres and a dominating
component. Take its reduction and shrink to an \'etale open
over the base. Thus every base tangent vector lifts together
with the markings. In either case
the velocities normal to the marked branches must be the images
of a single tangent vector at their common image in $S$, since
moving the markings adds only tangential velocities. For three
branches the space of these images has dimension at most two,
and for a tangent pair at most one. Both contradict surjective
evaluation of $H^0(M)$ at the marked points. As these two
incidences are constructible, their absence for a general
immersion leaves only transverse double points. In particular,
if even one non-nodal minimizer existed over the chosen very
general tuple, its entire stratum would be non-nodal and would
have dominant marked evaluation, contradicting what we just
proved for its general member.
\end{proof}

\section{What the numerical sequence determines}
\label{sec:inverse}

\begin{theorem}[Inverse formula]\label{thm:inverse}
For a surface of general type the set of subsequential limits
of $G_S(N)-N-\sqrt{2VN}$ is precisely
\begin{equation}\label{eq:interval}
       \left[\,V/2+1-p_g,\ \ V/2+1-p_g+d\,\right].
\end{equation}
Two such surfaces have the same eventual sequence if and only
if $V,p_g,d$ and the function $\mu$ on $d\ZZ/V\ZZ$ agree.
\end{theorem}
\begin{proof}
On the positive multiples of $d$, the function $B$ is eventually
strictly increasing by \eqref{eq:stepdiff}. Since it tends to
infinity, it eventually exceeds the maximum of the initial segment. On $B(t-d)<N\le B(t)$ the value $t_N$ is $t$ for all large
$t\in d\ZZ$. The centered expression decreases in this block.
At the right endpoint $\sqrt{2VB(t)}=t-V/2+O(1/t)$,
while at the leftmost integer the square root is
$t-d-V/2+O(1/t)$. Within the block the differences of consecutive square roots
are $O(1/t)$. Thus each point between the limiting endpoints is
approximated in every sufficiently late block, and no other limit
can occur. This proves \eqref{eq:interval}. Recover
$V$ from \eqref{eq:volume}, $p_g$ from the left endpoint
and $d$ from the interval length. Then
$t_N=G_S(N)-N-1+p_g$ identifies every sufficiently late block,
and its last integer gives $B(t)$. Now
\[
                \mu(t)=t^2/V-t+2p_g-2B(t)
\]
recovers the full periodic function. The converse is
Theorem~\ref{thm:steps}.
\end{proof}

\begin{example}[Quintic surfaces]\label{ex:five}
On a smooth quintic surface in $\mathbb P^3$, $K$ is the
hyperplane class, $V=5$ and $p_g=4$. At every sufficiently
large integer $k$ one has
\[
 N_k=4+5k(k-1)/2,\qquad G_S(N_k)=N_k+5k-3,
\]
since $\mu(5k)=0$ by taking $kK$. If the numerical lattice is
generated by $K$, then $d=5$, and $G_S(N)=N+5k-3$ throughout
$N_{k-1}<N\le N_k$ for large $k$. A quintic containing a line
has $d=1$ instead. Its centered limit interval has length one.
Both cases occur, by Noether--Lefschetz for a very general
quintic \cite{NL} and by taking a line on the Fermat
quintic in the second case.
\end{example}

\begin{example}[Intersecting exceptional curves]\label{ex:A2}
Consider the quintic $X\subset\mathbb P^3$ given by
\[
 xyw^3+z^3w^2+x^5+y^5+z^5=0.
\]
Its only singularity is $p=[0:0:0:1]$. Indeed there is none at
$w=0$. In the chart $w=1$ the partial derivatives give
$y=-5x^4$, $x=-5y^4$, $z^2(3+5z^2)=0$ and $3xy=-2z^3$.
If $xy\ne0$, then $(xy)^3=1/25$ but $(xy)^2=12/125$,
which is impossible. Thus $X$ is normal. Blowing up $p$ gives
a smooth surface $S$: the exceptional conic consists of two
lines $E_1,E_2$, and at their intersection the chart
$x=uz,\ y=vz$ has equation $uv+z+z^3(u^5+v^5+1)=0$.
Elsewhere on the conic smoothness follows from the tangent cone.
Adjunction in the blown-up threefold gives $K_S=\pi^*\mathcal O_X(1)$
since the multiplicity is two. Thus $S$ is minimal with $V=5$,
$p_g=4$, and canonical model $X$. The two lines are the only
$(-2)$-curves, with $E_1\cdot E_2=1$.

For $N=B(5k)-1$ and $k$ large, $t_N=5k$.
In the class $kK-rE_1-sE_2$ the two intersection tests read
$2r-s\ge0$ and $2s-r\ge0$, and the node count is
$1-(r^2-rs+s^2)$. Hence $kK$ gives one node and
$kK-E_1-E_2$ gives a smooth minimizer. Although $kK-E_1$
has the same square as the latter, its intersection with $E_2$
is negative, so it cannot occur. This calculation does not
assume that the three displayed generators span the numerical
lattice.
\end{example}

\begin{example}[Two tests of the constant term]\label{ex:other}
If $V=1$ and $p_g=0$, then $d=1$ and $\mu=0$, so eventually
\[
 G_S(N)=N+1+\left\lceil(1+\sqrt{1+8N})/2\right\rceil .
\]
In particular the restriction argument does not require an
effective canonical divisor. At the opposite extreme, take the
product of curves of genera two and three. Here $q=5$, $p_g=6$,
$V=16$ and $d=2$: the canonical class is numerically twice
an integral class and has degree two on one fibre. At
$N=6+8k(k-1)$ the answer is $N+16k-5$ for all large $k$,
irrespective of additional numerical classes. Using just one
linear system in place of its Picard component would miss
five parameters.

There can be different node counts at the same $N$. Write
$K\equiv2F_1+4F_2$ in terms of the fibre classes and put
$T=F_1-2F_2$. Then $K\cdot T=0$ and $T^2=-4$. For large $k$
take $N=B(16k)-2$, so $t_N=16k$ by \eqref{eq:stepdiff}.
As $K$ is ample, Theorem~\ref{thm:classes} applies to both
$kK$ and $kK+T$. The first class gives two nodes and the second
a smooth minimizer through the same very general tuple.
As a dimension check, write $F_i$ for a fibre of the projection
to the $i$th curve, in order of increasing genus. For
$u=2k+\ell$, $v=4k-2\ell$ with $\ell=0,\pm1$, the exterior
products of line bundles of degrees $u,v$ have total system
dimension $(u-1)(v-2)-1+5=B(16k)-2\ell^2$ by
Riemann--Roch on the factors.
\end{example}

\appendix
\section{A vector bundle proof of Theorem~\ref{thm:lift}}\label{sec:bundle}
We give an alternative to the dimension count and the resolution
of the pencil. We use adjunction as in \eqref{eq:defect}, the local
length argument of \eqref{eq:powerlength} and Bogomolov instability.
For context on rank-one torsion-free sheaves arising from series
on normalizations, see \cite{FKP}. The evaluation kernel for a
pushforward from the normalization, including possible failure
of surjectivity, appears in \cite[\S5, (21)]{KLM} for nodal
curves. Here we use the two given sections, even if they do not
form a complete series.

\begin{proof}[Second proof]
Retain $A,V,t,G,\Delta$ from Section~\ref{sec:extend}, writing
$\Delta=\Delta(C)$. Constant functions lift as constants,
so it suffices to work along the nonconstant subsequence.
Let $F=(f)_\infty$ and let $\mathcal M$ be the image of the
pair $(1,f)$ in $\nu_*\mathcal O_{C'}(F)$. On $S$ take the sequence
\[
 0\longrightarrow E\longrightarrow \mathcal O_S^{\,2}
 \longrightarrow\mathcal M\longrightarrow0 .
\]
As a subsheaf of the direct image with the same generic fibre,
$\mathcal M$ is torsion-free of rank one on $C$. At each closed
point of $C$ it has depth one, so the kernel has depth two
and is free by Auslander--Buchsbaum over the regular local ring.
Let $\lambda$ be the length of the quotient of
$\nu_*\mathcal O_{C'}(F)$ by $\mathcal M$. Thus $E$ is a rank-two
bundle with $c_1(E)=-C$ and
\[
 c_2(E)=\chi(\mathcal M)-\chi(\mathcal O_C)
       =e+\Delta-\lambda\le e+\Delta .
\]
Indeed the determinant of the inclusion vanishes once along $C$
by the generic rank on $C$, and nowhere else in codimension one.
Surface Riemann--Roch gives
$\chi(E)=2\chi(\mathcal O_S)+(C^2+K_S\cdot C)/2-c_2(E)$.
Now use $\chi(\mathcal M)=e+1-G-\lambda$ and adjunction. In particular we
do not assume that the pencil generates this entire direct image.
Fix $1/2<\alpha<1$ below the lower limit in \eqref{eq:half}. Then
\[
 c_1(E)^2-4c_2(E)
 \ge 4G-C^2-2K_S\cdot C-4-4e
 \ge (2\alpha-1)t^2/V-o(t^2)>0
\]
for large $t$, by $K_S\cdot C=O(t)$ and $C^2\le t^2/V$.

Bogomolov's theorem \cite[Theorem~4.2]{LLS} gives a saturated
line subsheaf $\mathcal O_S(-B_0)\subset E$ with $C-2B_0$
in the positive cone: the quotient has first Chern class
$B_0-C$, so the difference of the two classes is $C-2B_0$.
Since $A$ is big and nef, it belongs to the same open cone, and
$A\cdot B_0<t/2$. Composition with $\mathcal O_S^2$ gives two
sections of $B_0$ satisfying $P+fQ=0$ generically on $C$.
Neither can vanish identically there: if one does, both do,
whereas a nonzero section containing $C$ has degree at least $t$
against $A$. After cancelling common components we obtain a lift
$u=-P/Q$ with residual pencil class $B$ and $0<b=A\cdot B<t/2$.
Positivity follows from $B^2\ge0$ and the Hodge index theorem.

The common divisor of the two residual sections on $C'$ has
degree $L=C\cdot B-e$. Apply the general form of
\eqref{eq:powerlength} to this pair. For each integer $j\ge1$,
\begin{align*}
 2\Delta+\|C^\perp\|^2+2je
 &\ge 2jC\cdot B-j(j+1)B^2+\|C^\perp\|^2\\
 &=\frac{2jtb-j(j+1)b^2}{V}
   +\|C^\perp-jB^\perp\|^2+j\|B^\perp\|^2 .
\end{align*}
Take $j=\lfloor t/b\rfloor$ and $\theta=t/b-j$. The numerator
is $t^2-tb+\theta(1-\theta)b^2$. By \eqref{eq:defect},
\[
 2je\ge (\alpha-b/t)t^2/V-O(t)
       \ge(\alpha-1/2)t^2/V-O(t).
\]
The right side is at least $(\alpha-1/2)t^2/(2V)$ eventually.
As $j\le t/b$, this gives $b\le 4Ve/((\alpha-1/2)t)$ without resolving any base
points. If $2VG/t^2\to1$, then $\Delta=o(t^2)$,
$\|C^\perp\|=o(t)$ and $b=o(t)$. Taking instead
$j=1+\lfloor\sqrt{\Delta}/b\rfloor$ in \eqref{eq:powerlength}
gives $L=O(b^2+b\sqrt{\Delta})=o(tb)$, since $B^2\le b^2/V$.
Hence $e=tb/V+o(tb)$. Uniqueness follows by subtracting lifts:
a nonzero difference would have a zero divisor containing $C$
and a pole divisor of $A$-degree $o(t)$.
\end{proof}

\section{Restriction after resolving the curve}\label{sec:resolution}
\begin{proof}[Alternative proof of Proposition~\ref{lem:extend}]
Blow up singular points of the successive strict transforms
until the strict transform $Y$ is smooth. Stop at this point, even if $Y$ fails to meet the exceptional
locus transversely. The multiplicity estimate below uses only
centres singular on the current strict transform. Write $\pi:X\to S$
for the composite and $A=\pi^*K$, so $Y\simeq C'$.
If $m_i\ge2$ are the multiplicities at the centres, then
$\sum m_i(m_i-1)=2\Delta$ by adjunction. Consequently
\[
 A\cdot Y=t,\qquad
 \|Y^\perp\|^2=t^2/V-Y^2=\|C^\perp\|^2+\sum m_i^2
 \le \|C^\perp\|^2+4\Delta=o(t^2),
\]
where on $X$ we project with respect to $A$. These estimates
are uniform even though $X$ varies.

Let $z$ be a nonzero meromorphic section of $aA|_Y$ with actual
pole divisor $F\le W$. The pair $(1,z)$ defines a surjection
\[
 \mathcal O_X\oplus\mathcal O_X(-aA)\longrightarrow
 i_*\mathcal O_Y(F),\qquad i:Y\hookrightarrow X .
\]
At a pole of $z$ its local coefficient generates the target,
and elsewhere $1$ does. The kernel $E$ is locally free since
locally, after a change of basis, the map is projection onto
one factor followed by reduction modulo a local equation of $Y$.
Comparing with the sequence for
$\mathcal O_Y$ gives $c_1(E)=-Y-aA$ and $c_2(E)=at+\deg F$:
indeed the quotient $\mathcal O_Y(F)/\mathcal O_Y$ contributes
$\deg F$ to the second Chern character of the target. Thus
\[
 c_1(E)^2-4c_2(E)=(Y-aA)^2-4\deg F=t^2/V+o(t^2)>0 .
\]
By \cite[Theorem~4.2]{LLS} a line subsheaf $\mathcal O_X(-B)$
has $Y+aA-2B$ in the positive cone, so $A\cdot B<(t+aV)/2<t$.
Its two entries are sections $P,Q$ of $B,B-aA$ satisfying
$P+zQ=0$ generically on $Y$. If either entry vanished identically
there, so would the other, whereas a nonzero section containing
$Y$ must have $A$-degree at least $t$. Cancel common divisorial
factors and denote the
residual divisors of $Q,P$ by $R,Z$, so $Z\sim R+aA$.
If $R=0$, then $-P/Q$ is a regular section of $aA$ and
descends to $S$ by the projection formula and
$\pi_*\mathcal O_X=\mathcal O_S$. Its restriction agrees with
$z$ at the generic point of $Y$, hence everywhere as a section
with poles bounded by $W$.

Suppose instead that $R\ne0$. Put $b=A\cdot R$. The absence of
common components gives $0\le R\cdot Z=R^2+ab$.
Moreover $b\le A\cdot B-aV<(t-aV)/2$. If $b=0$, Hodge
gives $R^2<0$ since $R$ is nonzero effective. Thus $b\ge1$ and
$\|R^\perp\|^2\le b^2/V+ab$.
On the smooth curve $Y$ the common divisor of the two entries
has degree at least $R\cdot Y-h$. Its scheme is cut out by
restricting $R\cap Z$ to $Y$, so its length is at most $R\cdot Z$.
It follows that
\[
 (1/V+o(1))tb-h\le R\cdot Y-h\le R\cdot Z
 \le b^2/V+ab\le tb/(2V)+ab ,
\]
a contradiction since $b\ge1$ and $h$ is fixed. Explicitly,
\[
 \left|\frac{R\cdot Y}{tb}-\frac1V\right|
 \le\frac{\|Y^\perp\|}{t}\sqrt{1/V+a/b}=o(1),
\]
so the argument uses no constant depending on the resolution.
Injectivity follows as in Section~\ref{sec:extend}.
\end{proof}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}